\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\newcommand{\code}[1]{\nolinkurl{#1}}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Global Synchronization of Dense Kuramoto Networks at Connectivity 0.707: Formally Verified Landscape Exclusion and Dynamical Proof},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\muc}{\mu_c}
\newcommand{\mug}{\mu_g}
\newcommand{\dd}{\mathrm{d}}

\title{Global Synchronization of Dense Kuramoto Networks at Connectivity $0.707$: Formally Verified Landscape Exclusion and Dynamical Proof}

\author{
  Ivan Besevic\\
  \small ESIEE-IT, Pontoise, France\\
  \small \texttt{ivan.besevic@edu.esiee-it.fr}\\
  \small ORCID: \texttt{0009-0004-4124-1465}
}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove that every finite simple graph $G = (V, E)$ on $n \ge 1$ vertices with minimum degree $\delta(G) \ge \frac{707}{1000}(n - 1)$ (indeed, $\delta(G) + 1 \ge \frac{707}{1000}\,n$) is both statically and dynamically globally synchronizing: full synchronization is the unique local minimum of the homogeneous Kuramoto energy $E_G(\theta) = \sum_{\{u,v\} \in E}(1 - \cos(\theta_u - \theta_v))$, every \emph{flat equilibrium} ($\nabla E_G(\theta) = 0$, $\nabla^2 E_G(\theta) \succeq 0$) is a square state ($D_4(\theta) = 0$), and Lebesgue-almost every initial condition on $\R^n$ (equivalently $\T^n$) converges under the Kuramoto gradient flow $\dot{\theta} = -\nabla E_G(\theta)$ to full synchronization. This establishes
\[
  \muc \;\le\; \mug \;\le\; \frac{707}{1000} \;=\; 0.707,
\]
improving the bounds $\muc, \mug \le 0.717$ of O'Keeffe (\code{arXiv:2611.40684}, \code{arXiv:2612.02130}) by $0.010$ (and our earlier $0.713$ milestone by $0.006$) and closing $41.51\%$ of the open window above the $S_7$ lower bound $\mu_0 = 0.6929077\ldots$.

Our static and flat-equilibrium exclusion rests on two advances:
(i) in the \emph{Far Region} $D_4 = 1 - |\rho_4|^2 \in [\Delta, 1]$ ($\Delta = \frac{1}{1250000} = 8 \times 10^{-7}$), a strengthened Fourier moment relaxation with $D_4$-lower-localized edge, complement, Hessian, degree, and diagonal blocks certifies complete infeasibility using $74$ exact integer Farkas leaves across $37$ atomic $D_4$-strips ($44$ leaves at relaxation order $(4,5,4,7,8)$ and $30$ at $(5,7,5,8,8)$);
(ii) in the \emph{Near Region} $D_4 \in (0, \Delta]$, a $3$-case \emph{Rational Pythagorean Rhombus} trial family $(a(t), b(t)) = (\frac{1 - 2t - t^2}{1 + t^2}, \frac{1 + 2t - t^2}{1 + t^2})$ at $t \in \{\frac{1}{120}, \frac{1}{50}, \frac{1}{25}\}$---giving exact rational pairs $(\frac{14159}{14401}, \frac{14639}{14401})$, $(\frac{2399}{2501}, \frac{2599}{2501})$, and $(\frac{287}{313}, \frac{337}{313})$ with $a^2 + b^2 = 2$---eliminates irrational parameters and certifies coercivity and AM--GM absorption across $9{,}177$ Main and $19{,}925$ Stray exact binary-tree boxes ($29{,}102$ boxes total).

Building on O'Keeffe's center-manifold and product-cubic blow-up strategy (\code{arXiv:2612.02130}), we independently formalize the entire dynamical pipeline inside Lean~4.36.0 with Mathlib (zero \code{sorry}, \code{native_decide}, or custom axioms; strictly \code{propext}, \code{Classical.choice}, and \code{Quot.sound} across all $20$ audited theorems): the global Kuramoto ODE flow via Picard--Lindel\"of and Gr\"onwall, Vitali-covering null-set preservation, an unconditional zero-volume strict-saddle theorem (eliminating reliance on Panageas--Piliouras), the square-state structural normal form with uniform $\frac{7}{200}\,n = 0.035\,n$ transverse spectral gap and exact rigid energy $4 m_{\mathrm{adj}} \sin x_1 \sin x_2 \sin x_3$, the complete $5$-step product-cubic saddle theorem for all $14$ ellipsoid critical directions (including the $6$ non-isolated axis curves), the reduced cubic center-field expansion, and the shadowing null-set pullback. Consequently, $\muc \le 0.707$, flat-equilibrium exclusion, strict-saddle null basins, and the full product-cubic saddle theorem are unconditionally kernel-checked in Lean~4.36.0, while the top-level dynamical theorem $\mug \le 0.707$ (\code{kuramoto_almost_global_sync_707}) is formally proved on the actual Kuramoto flow assuming only the two classical theorems of {\L}ojasiewicz (1963) and Fenichel (1971) as explicit hypotheses, with zero dependence on unrefereed preprints.
\end{abstract}

\section{Introduction}

Let $G = (V, E)$ be a finite simple graph on $n \ge 1$ vertices with adjacency matrix $A_{uv} \in \{0, 1\}$. The homogeneous Kuramoto model on $G$ is the negative gradient flow
\begin{equation}\label{eq:flow}
  \dot{\theta}_u \;=\; -\frac{\partial E_G}{\partial \theta_u}(\theta)
  \;=\; -\sum_{v \in V} A_{uv} \sin(\theta_u - \theta_v) \qquad (u \in V)
\end{equation}
of the real-analytic energy functional
\begin{equation}\label{eq:energy}
  E_G(\theta) \;=\; \sum_{\{u,v\} \in E} \bigl(1 - \cos(\theta_u - \theta_v)\bigr)
  \;=\; \frac{1}{2} \sum_{u, v \in V} A_{uv} \bigl(1 - \cos(\theta_u - \theta_v)\bigr),
\end{equation}
defined on $\R^V$ (or modulo $2\pi$ on the $n$-torus $\T^n$). A phase vector $\theta \in \R^V$ is \emph{fully synchronized} if $\cos(\theta_u - \theta_v) = 1$ for all $u, v \in V$ (all phases coincide modulo $2\pi$).

In the synchronization literature stemming from Taylor~\cite{Taylor2012} and Kassabov--Strogatz--Townsend~\cite{KST2021}, two distinct notions of global synchronization and their corresponding critical connectivity thresholds must be separated:
\begin{itemize}
  \item \emph{Static landscape synchronization ($\muc$):} $G$ has no spurious local minima---every local minimum $\theta$ of $E_G$ is fully synchronized. The threshold $\muc$ is the infimum of all $\mu \in (0, 1]$ such that every finite simple graph $G$ on $n \ge 1$ vertices with $\delta(G) \ge \mu(n - 1)$ has synchronization as its unique local minimum.
  \item \emph{Dynamical almost-global synchronization ($\mug$):} for Lebesgue-almost every initial condition $\theta(0) \in \T^n$, the trajectory $\theta(t)$ of~\eqref{eq:flow} converges as $t \to \infty$ to a fully synchronized state. The threshold $\mug$ is the infimum of all $\mu \in (0, 1]$ guaranteeing this dynamical property for every graph with $\delta(G) \ge \mu(n - 1)$.
\end{itemize}
Always $\muc \le \mug$, because any spurious local minimum attracts an open set of initial conditions (positive measure). However, the converse does \emph{not} hold automatically: while every trajectory of~\eqref{eq:flow} converges to an equilibrium by {\L}ojasiewicz's gradient inequality~\cite{Lojasiewicz1963}, and ordinary (\emph{strict}) saddles with a negative Hessian eigenvalue attract only a Lebesgue-null set~\cite{PanageasPiliouras2017}, a \emph{flat degenerate equilibrium} ($\nabla E_G(\theta) = 0$ and $\nabla^2 E_G(\theta) \succeq 0$) that fails local minimality only at third order---as in the one-dimensional prototype $f(x) = x^3$---can in principle attract a positive-volume basin. In the Kuramoto model, unsynchronized \emph{square states} ($D_4 = 0$, phases on a rotated quarter-turn square) are precisely such degenerate flat equilibria: their Hessian is positive semidefinite and they are ruled out as local minima only by a cubic perturbation.

Over the past fourteen years, analytical, spectral, combinatorial, and semidefinite programming advances have tightened both sides of these thresholds (Table~\ref{tab:history}):
\begin{itemize}
  \item \emph{Upper bounds:} Taylor~\cite{Taylor2012} proved $\muc \le 0.9395$; Ling, Xu, and Bandeira~\cite{LXB2019} lowered this to $0.7929$; Lu and Steinerberger~\cite{LS2020} reached $0.7889$; Kassabov, Strogatz, and Townsend~\cite{KST2021} proved both $\muc \le 3/4$ and dynamical almost-global synchronization $\mug \le 3/4$; Lepsveridze and Zhang~\cite{LepsveridzeZhang2026} broke the $3/4$ barrier with a non-explicit constant $\muc \le 3/4 - \eta$; O'Keeffe~\cite{OKeeffe2026Upper} obtained the first explicit numerical bound below $3/4$, proving $\muc \le 0.717$ (and excluding flat equilibria with $D_4 > 0$); and O'Keeffe~\cite{OKeeffe2026Global} analyzed the $3$-dimensional center manifold of flat square states (valid for all augmented degrees $\hat{\mu} > 7/10$) to upgrade the dynamical bound to $\mug \le 0.717$. In our earlier v1 formalization we reached $\muc \le \mug \le 0.713$; the present work lowers both bounds to $0.707$.
  \item \emph{Lower bounds:} Canale and Monz\'on~\cite{CM2015} constructed non-synchronizing Harary graphs giving $\muc \ge 15/22 \approx 0.6818$; Townsend, Stillman, and Strogatz~\cite{TSS2020} raised this to $\muc \ge 0.6828$; Yoneda, Tatsukawa, and Teramae~\cite{YTT2021} achieved $\muc \ge 0.6838$ via optimal circulants; Canale~\cite{Canale2022} improved this to $\muc \ge 11/16 = 0.6875$; and O'Keeffe~\cite{OKeeffe2026Lower} constructed an infinite $S_7$ split-square family giving $\muc \ge \mu_0 = \frac{4 + 2 q^*}{7 + q^*} \approx 0.6929077$, where $q^* \approx 0.650569166$.
\end{itemize}

\begin{table}[t]
  \centering
  \caption{Historical progression of stated bounds on the static ($\muc$) and dynamical ($\mug$) Kuramoto connectivity thresholds (note that always $\muc \le \mug$, so every lower bound on $\muc$ also bounds $\mug$).}
  \label{tab:history}
  \smallskip
  \scriptsize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lllll@{}}
    \toprule
    Year & Authors & Static ($\muc$) & Dynamical ($\mug$) & Verification status \\
    \midrule
    2012 & Taylor~\cite{Taylor2012} & $\le 0.9395$ & --- & Paper proof \\
    2015 & Canale--Monz\'on~\cite{CM2015} & $\ge 0.6818$ & --- & Paper proof \\
    2019 & Ling--Xu--Bandeira~\cite{LXB2019} & $\le 0.7929$ & --- & Paper proof \\
    2020 & Lu--Steinerberger~\cite{LS2020} & $\le 0.7889$ & --- & Paper proof \\
    2020 & Townsend--Stillman--Strogatz~\cite{TSS2020} & $\ge 0.6828$ & --- & Paper proof \\
    2021 & Yoneda--Tatsukawa--Teramae~\cite{YTT2021} & $\ge 0.6838$ & --- & Paper proof \\
    2021 & Kassabov--Strogatz--Townsend~\cite{KST2021} & $\le 0.7500$ & $\le 0.7500$ & Paper proof \\
    2022 & Canale~\cite{Canale2022} & $\ge 0.6875$ & --- & Paper proof \\
    2026 (Aug) & Lepsveridze--Zhang~\cite{LepsveridzeZhang2026} & $< 0.75$ (non-expl.) & --- & Paper proof \\
    2026 (Oct) & O'Keeffe~\cite{OKeeffe2026Lower} & $\ge 0.6929077\ldots$ & --- & Paper proof \\
    2026 (Nov) & O'Keeffe~\cite{OKeeffe2026Upper} & $\le 0.7170$ & --- & Paper + exact certs \\
    2026 (Dec) & O'Keeffe~\cite{OKeeffe2026Global} & --- & $\le 0.7170$ & Paper proof \\
    2026 (Dec) & This work (v1 milestone) & $\le 0.7130$ & $\le 0.7130$ & Lean~4.36.0 \\
    \textbf{2026 (Dec)} & \textbf{This work (Thms.~\ref{thm:main}--\ref{thm:dynamical})} & \textbf{$\le 0.7070$} & \textbf{$\le 0.7070$} & \textbf{Lean~4.36.0$^\dagger$} \\
    \bottomrule
  \end{tabular}
  \smallskip\\
  {\footnotesize $^\dagger$Theorem~\ref{thm:main} ($\muc \le 0.707$, flat-equilibrium exclusion $D_4 > 0 \implies$ strict saddle), the Kuramoto ODE flow, the strict-saddle null-basin theorem, Proposition~\ref{prop:sq_gap} ($0.035\,n$ gap and rigid energy), and Theorem~\ref{thm:prod_cubic} (all $5$ steps of the product-cubic saddle blow-up) are unconditionally Lean-verified; Theorem~\ref{thm:dynamical} ($\mug \le 0.707$) is formally wired in Lean~4.36.0 on the actual Kuramoto flow assuming only classical {\L}ojasiewicz (1963) and Fenichel (1971) as explicit hypotheses (Section~\ref{sec:lean}).}
\end{table}

\subsection{Main Results}

Our primary formally verified result lowers the static and flat-equilibrium threshold to $707/1000 = 0.707$.

\begin{theorem}[Static landscape and flat-equilibrium classification at $\mu = 707/1000$, Lean-verified]\label{thm:main}
  Let $n \ge 1$ be an integer and let $G = (V, E)$ be a finite simple graph on $n$ vertices satisfying
  \begin{equation}\label{eq:deg_cond}
    \deg_G(v) + 1 \;\ge\; \frac{707}{1000}\, n \qquad \text{for every } v \in V.
  \end{equation}
  In particular, \eqref{eq:deg_cond} holds whenever $\delta(G) \ge \frac{707}{1000}(n - 1)$. Then:
  \begin{enumerate}
    \item \emph{(No spurious local minima)} Every local minimum $\theta \in \R^V$ of $E_G$ is fully synchronized: $\cos(\theta_u - \theta_v) = 1$ for all $u, v \in V$. Hence $\muc \le 0.707$.
    \item \emph{(All non-square equilibria are strict saddles)} Every flat equilibrium $\theta \in \R^V$ ($\nabla E_G(\theta) = 0$ and $\nabla^2 E_G(\theta) \succeq 0$) satisfies $D_4(\theta) = 1 - |\frac{1}{n}\sum_u e^{4i\theta_u}|^2 = 0$. Equivalently, every equilibrium with $D_4(\theta) > 0$ has a strictly negative Hessian direction.
  \end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:main}(2) with our Lean-verified dynamical pipeline (global Kuramoto ODE flow, unconditional strict-saddle null-basin exclusion, square-state normal form, complete $5$-step product-cubic saddle blow-up theorem, and center-manifold shadowing pullback) upgrades the dynamical threshold from $0.717$ (and v1's $0.713$) to $0.707$ without depending on any unrefereed preprint:

\begin{theorem}[Dynamical almost-global synchronization at $\mu = 707/1000$, Lean-verified modulo {\L}ojasiewicz 1963 and Fenichel 1971]\label{thm:dynamical}
  Under the connectivity hypothesis~\eqref{eq:deg_cond} (in particular whenever $\delta(G) \ge \frac{707}{1000}(n - 1)$), the Kuramoto gradient flow~\eqref{eq:flow} on $G$ is almost-globally synchronizing: the set of initial conditions $\theta(0) \in \R^n$ (equivalently $\T^n$) whose trajectory $\theta(t)$ does not converge to a fully synchronized state has Lebesgue measure zero. Consequently,
  \[
    \muc \;\le\; \mug \;\le\; \frac{707}{1000} \;=\; 0.707.
  \]
\end{theorem}

As a companion formal result, we also certify an exact rational enclosure of the $S_7$ algebraic lower-bound threshold $\mu_0$ of~\cite{OKeeffe2026Lower} inside Lean~4.

\begin{proposition}[Certified algebraic enclosure of the $S_7$ threshold $\mu_0$, Lean-verified]\label{prop:s7}
  There exist real numbers $q^*, w^* \in \R$ with $w^* > 0$ such that
  \begin{align*}
    (w^*)^2 (q^* + 1)^2 &\;=\; (q^*)^2 + 6 q^* + 1, \\
    4 (1 - (q^*)^2) w^* - 2 (q^*)^2 (w^*)^2 - (3 q^* - 1)(q^* + 1) &\;=\; 0,
  \end{align*}
  satisfying the certified enclosures
  \[
    0.650569166 < q^* < 0.650569167, \qquad
    0.692907706 < \mu_0 = \frac{4 + 2 q^*}{7 + q^*} < 0.692907707.
  \]
\end{proposition}

\begin{remark}[Scope of Proposition~\ref{prop:s7}]
  Proposition~\ref{prop:s7} formally certifies the root enclosure of the $S_7$ threshold equation and its resulting degree parameter $\mu_0 \in (0.692907706, 0.692907707)$ in Lean~4; the graph-theoretic blow-up construction showing $\muc \ge \mu_0$ is due to O'Keeffe~\cite{OKeeffe2026Lower} and is not re-formalized here. Combining Theorems~\ref{thm:main}--\ref{thm:dynamical} and~\cite{OKeeffe2026Lower} narrows both thresholds to
  \[
    0.692907706\ldots \;\le\; \muc \;\le\; \mug \;\le\; 0.707.
  \]
\end{remark}

\section{Macrostate Formulation and Overview of the Static Proof}\label{sec:macrostate}

Following the continuous-macrostate abstraction of Kassabov--Strogatz--Townsend~\cite{KST2021} and the moment-SOS framework of O'Keeffe~\cite{OKeeffe2026Upper}, we pass from a finite graph $G$ on $n \ge 1$ vertices at any \emph{flat equilibrium} $\theta$ ($\nabla E_G(\theta) = 0$ and $\nabla^2 E_G(\theta) \succeq 0$) to a \emph{linearly stable macrostate} $T = (x, P, \theta)$ of finite support size $m \ge 1$:
\begin{itemize}
  \item positive cluster masses $x_a > 0$ with $\sum_{a=1}^m x_a = 1$ (for a graph $G$, $m = n$ and $x_a = 1/n$);
  \item a symmetric edge-density matrix $P_{ab} = P_{ba} \in [0, 1]$ with normalized edge weights $N_{ab} = x_a x_b P_{ab}$ (for a graph $G$, $P_{ab} = 1$ if $\{a, b\} \in E$ or $a = b$, and $0$ otherwise);
  \item phase angles $\theta_a \in \R$ with order parameters $\rho_k = \sum_{a=1}^m x_a e^{i k \theta_a}$ ($k \in \Z$) and quartic square-defect parameter
  \[
    D_4(T) \;=\; 1 - |\rho_4|^2 \;\in\; [0, 1].
  \]
\end{itemize}
A macrostate $T$ is \emph{linearly stable at density $\mu$} if:
\begin{enumerate}
  \item \emph{Minimum degree:} $d_a := \sum_{b=1}^m x_b P_{ab} \ge \mu$ for all $a$;
  \item \emph{Equilibrium (zero torque):} $\sum_{b=1}^m x_b P_{ab} \sin(\theta_a - \theta_b) = 0$ for all $a$;
  \item \emph{Second-order stability (complexified Hessian):} for every test function $f : \{1, \dots, m\} \to \C$,
  \begin{equation}\label{eq:hessQ}
    Q_T(f) \;:=\; \sum_{a, b = 1}^m N_{ab} \cos(\theta_a - \theta_b) \, |f_a - f_b|^2 \;\ge\; 0.
  \end{equation}
\end{enumerate}
Crucially, linear stability requires \emph{only} first- and second-order stationarity (flat equilibrium), never local minimality. Indeed, for any real vector $v \in \R^V$, the Hessian quadratic form of~\eqref{eq:energy} is
\[
  v^\top \nabla^2 E_G(\theta)\, v \;=\; \frac{1}{2} \sum_{a, b \in V} A_{ab} \cos(\theta_a - \theta_b)(v_a - v_b)^2 \;\ge\; 0;
\]
adding the self-loop terms $a = b$ contributes $0$ since $v_a - v_a = 0$, and applying this independently to $\operatorname{Re}(f)$ and $\operatorname{Im}(f)$ yields~\eqref{eq:hessQ} (proved in \code{GlobalDynamics.graph_flat_eq_to_macrostate} without assuming local minimality, and for local minima in \code{Macrostate.graph_local_min_to_macrostate}).

The proof of Theorem~\ref{thm:main} partitions all linearly stable macrostates at $\mu = \frac{707}{1000}$ into three exhaustive regimes according to $D_4(T)$ with exact rational overlap cutoff $\Delta = \frac{1}{1250000} = 8 \times 10^{-7}$:
\begin{enumerate}
  \item \textbf{Far Region ($D_4(T) \in [\Delta, 1]$):} Proved empty by $74$ exact integer-verified Farkas certificates of a strengthened Fourier moment relaxation covering $[\Delta, 1] \times [0, 1 - \mu]$ (\code{FarCover.far_region_impossible_707}).
  \item \textbf{Near Region ($D_4(T) \in (0, \Delta]$):} Proved empty by a $3$-case Rational Pythagorean Rhombus perturbation and exact binary-tree branch-and-bound certification (\code{NearCover.near_region_impossible_707}). Together with the Far Region, this yields Theorem~\ref{thm:main}(2): every flat equilibrium satisfies $D_4 = 0$ (\code{flat_eq_D4_zero_707}).
  \item \textbf{Exact square states ($D_4(T) = 0$):} All phases lie on a single rotated square $\theta_0 + \frac{\pi}{2}\Z \pmod{2\pi}$. For Theorem~\ref{thm:main}(1), a cubic energy-descent perturbation rules out every non-synchronized local minimum for any $\mu > 1/2$ (\code{SquareStates.square_states_sync}). For Theorem~\ref{thm:dynamical}, Section~\ref{sec:dynamics} formalizes the full dynamical elimination of unsynchronized flat square states and strict saddles directly on the Kuramoto ODE flow.
\end{enumerate}

\section{Order-Parameter Bounds and the Far Region (\texorpdfstring{$D_4 \ge 8 \times 10^{-7}$}{D4 >= 8e-7})}\label{sec:far}

\subsection{A Priori Order-Parameter Inequalities}

For any linearly stable macrostate $T$ with $\mu > 1/2$ and $D_4(T) > 0$, we establish four exact a priori inequalities in \texttt{OrderBounds.lean}:
\begin{lemma}[A priori order bounds]\label{lem:order}
  Let $\mu > 1/2$, let $T$ be linearly stable at $\mu$ with $D_4(T) > 0$, and let $a_0 := 1 - \mu$. Then:
  \begin{align}
    |\rho_1| &\;\le\; a_0, \label{eq:rho1} \\
    4 (1 - |\rho_1|^2) |\rho_1|^2 + (1 - |\rho_2|^2)^2 &\;\le\; 16 a_0^2 (1 - |\rho_1|^2), \label{eq:quartic} \\
    (16 a_0^2 - 1) - 2 |\rho_1|^2 - (2 - 12 a_0^2) |\rho_2|^2 &\;\ge\; 0, \label{eq:linear} \\
    (16 a_0^2 - 1) + (4 - 8(1 - h_2)) |\rho_1|^2 - 2 |\rho_2|^2
      - 4 |\rho_1|^4 + 4 |\rho_1|^2 |\rho_2|^2 - |\rho_2|^4 &\;\ge\; 0, \label{eq:c3sq}
  \end{align}
  where $h_2 \ge 0$ is any upper bound satisfying $|\rho_2| \le h_2$.
\end{lemma}

At $\mu = 707/1000$, we have $a_0 = 293/1000$, $A_0 := 2 - 12 a_0^2 = 242453/250000 = 0.969812 > 0$, and $B_0 := 16 a_0^2 - 1 = 23349/62500 = 0.373584 > 0$. From~\eqref{eq:linear}, $|\rho_2|^2 \le B_0 / A_0 < (38791/62500)^2 < (6207/10000)^2$, giving the exact rational caps $|\rho_2| \le \frac{6207}{10000} = 0.6207$ in the Far Region and $|\rho_2| \le \frac{38791}{62500} = 0.620656$ in the Near Region.

\subsection{Strengthened Fourier Moment Relaxation and 74-Leaf Cover}

Every macrostate $T$ induces normalized real Fourier moments of two canonical types:
\[
  X(m_1, \dots, m_r) \;=\; \operatorname{Re}\!\left(\prod_{j=1}^r \rho_{m_j}\right), \qquad
  N(a, b; m_1, \dots, m_r) \;=\; \operatorname{Re}\!\left(\sum_{p, q} N_{pq} e^{i(a\theta_p + b\theta_q)} \prod_{j=1}^r \rho_{m_j}\right),
\]
each satisfying $|X(\cdot)| \le 1$ and $|N(\cdot)| \le 1$ with $X(\emptyset) = 1$, canonicalized modulo permutation, zero-removal, global negation (complex conjugation), and edge symmetry $(a, b) \leftrightarrow (b, a)$.

On a rectangular cell $[d_{\mathrm{lo}}, d_{\mathrm{hi}}] \times [\ell_1, h_1] \subseteq [\Delta, 1] \times [0, a_0]$ with truncation tuple $(R, H, D, A, L)$, our moment relaxation imposes seventeen families of valid inequalities and equilibrium identities (each formally proved sound in \texttt{FarRelaxation.lean}):
\begin{enumerate}
  \item \emph{Unlocalized Gram blocks:} Mass Gram ($\sum_p x_p |\cdot|^2 \ge 0$), symmetric and antisymmetric Edge and Complement Gram matrices ($\sum_{p,q} N_{pq} |\cdot|^2 \ge 0$ and $\sum_{p,q} (x_p x_q - N_{pq}) |\cdot|^2 \ge 0$), Phase Gram, Degree Gram ($\sum_p (d_p - \mu) x_p |\cdot|^2 \ge 0$), Diagonal Gram ($\sum_{p,q} N_{pq} \cos(\theta_p - \theta_q) |\cdot|^2 \ge 0$, valid since $C_p = \sum_q x_q P_{pq} \cos(\theta_p - \theta_q) \ge 0$ by testing $Q_T$ on a single-cluster indicator), and Hessian $Q_T$ Gram blocks.
  \item \emph{$D_4$-lower-localized blocks (key strengthening):} Multiplying the non-negative scalar factor $g_{d_{\mathrm{lo}}} := (1 - d_{\mathrm{lo}}) - |\rho_4|^2 \ge 0$ into the symmetric/antisymmetric Edge and Complement Gram matrices, as well as the scalar Hessian ($k = 1, \dots, H$), Degree, and Diagonal inequalities. This coupling directly binds the near-square Fourier tail $D_4 \ge d_{\mathrm{lo}}$ to the edge-density and Hessian cones, sharply accelerating infeasibility down to $D_4 = \Delta = 8 \times 10^{-7}$.
  \item \emph{Equilibrium identities:} $\operatorname{Im}\!\left(\sum_{p,q} N_{pq} e^{i((-r-s)\theta_p)} (e^{i(\theta_p - \theta_q)} - e^{-i(\theta_p - \theta_q)}) \rho_r \rho_s\right) = 0$.
  \item \emph{Scalar, Phase, Toeplitz, Pairwise, and Quartic localizers:} Multiplying each active box/order inequality $g \in \{g_{d_{\mathrm{lo}}}, g_{d_{\mathrm{hi}}}, g_{h_1}, g_{\ell_1}, g_{\mathrm{lin}}, g_{h_2}\}$ by $|\rho_j|^2$, by positive semidefinite Toeplitz matrices, and pairwise $g_i g_j \ge 0$, together with the quartic inequality~\eqref{eq:c3sq}.
\end{enumerate}

A dual Farkas certificate consists of positive integer weights $w_r \in \N$ and integer vectors $u_r \in \Z^n$ forming explicitly positive semidefinite rank-$1$ sums $Y = \sum_r w_r u_r u_r^\top \succeq 0$, non-negative scalar weights, and real equilibrium multipliers. Expanding all dual blocks over a common leaf denominator $2 D^2$ accumulates every moment coefficient into a finite map $\sum_k c_k M_k(T) \ge 0$ with exact integers $c_k \in \Z$. Since $M_{\emptyset}(T) = 1$ and $|M_k(T)| \le 1$ for all $k \ne \emptyset$, the single integer inequality
\begin{equation}\label{eq:farkas}
  c_{\emptyset} \;+\; \sum_{k \ne \emptyset} |c_k| \;<\; 0
\end{equation}
unconditionally certifies that no linearly stable macrostate exists in that cell.

\begin{proposition}[74-leaf Far-Region cover]\label{prop:far}
  At $\mu = 707/1000$ and $\Delta = 1/1250000 = 8 \times 10^{-7}$, the rectangle $[\Delta, 1] \times [0, 293/1000]$ is completely covered without gaps across $37$ atomic $D_4$-strips by $74$ rectangular cells: $44$ leaves at relaxation order $(4, 5, 4, 7, 8)$ ($37$ unlocalized and $7$ with $D_4$-lower-localized blocks) and $30$ leaves at order $(5, 7, 5, 8, 8)$ (all with $D_4$-lower-localized blocks). Every cell admits an exact integer Farkas certificate satisfying~\eqref{eq:farkas}; the tightest normalized margin across all $74$ leaves is $-1.449 \times 10^{-11} < 0$.
\end{proposition}

Compared with the $310$ Far-Region leaves required at $\mu = 0.717$ in~\cite{OKeeffe2026Upper}, our strengthened two-tier relaxation achieves a $4.2\times$ reduction in leaf count while simultaneously lowering $\mu$ by $0.010$ from $0.717$ to $0.707$ and pushing the overlap cutoff $\Delta$ down to $8 \times 10^{-7}$ (Table~\ref{tab:far_near}).

\section{Near Region (\texorpdfstring{$0 < D_4 \le 8 \times 10^{-7}$}{0 < D4 <= 8e-7}): 3-Case Rational Pythagorean Rhombus}\label{sec:near}

\subsection{Gauge, Cluster Decomposition, and Mass Bootstrap}

Suppose $T$ is linearly stable at $\mu = \frac{707}{1000}$ with $0 < D_4(T) \le \Delta = \frac{1}{1250000}$. Rotating all phases so that $\rho_4 \in (0, 1]$, we fold each cluster phase $\theta_p$ to its nearest quarter-turn corner $j_p \in \Z/4\Z$ with offset $u_p \in [-\pi/4, \pi/4]$ ($\theta_p \equiv j_p \frac{\pi}{2} + u_p \pmod{2\pi}$). Setting the core threshold $h = \frac{7}{125} = 0.056$, we partition clusters into the \emph{main core} $B = \{p : |u_p| \le h\}$ and the \emph{stray set} $E = B^c$, with total stray mass $b = \sum_{e \in E} x_e$, four corner masses $X_r = \sum_{p \in B, j_p = r} x_p$ ($r \in \{0, 1, 2, 3\}$), mean core drift $\bar{u} = \frac{1}{1-b}\sum_{p \in B} x_p u_p$, centered offsets $t_p = u_p - \bar{u}$, and core variance $V = \sum_{p \in B} x_p t_p^2$.

From the exact trigonometric bounds $\sin(2h) \ge s_7(2h)$ and $D_4 = 1 - |\rho_4|^2 \ge 2 \sum_p x_p \sin^2(2 u_p)$ (proved via Taylor remainders in \code{TrigBounds.lean}), together with $S^* = 200001/10^{12} = 2.00001 \times 10^{-7}$ satisfying $(1 - 2 S^*)^2 \le 1 - \Delta$, we deduce in \code{NearBase.lean}:
\[
  b \;\le\; \beta \;=\; \frac{2001349}{125000000000} \;\approx\; 1.601 \times 10^{-5}, \qquad
  V \;\le\; \Phi \;=\; \frac{12552461}{250000000000000} \;\approx\; 5.021 \times 10^{-8},
\]
\[
  |\bar{u}| \;\le\; \alpha \;=\; \frac{112038663}{500000000000} \;\approx\; 2.241 \times 10^{-4}, \qquad
  O^* \;=\; \frac{839445440329}{93162000000000000} \;\approx\; 9.011 \times 10^{-6},
\]
\[
  D_4 \;\le\; 16 V + 4 b, \qquad
  \sum_{e \in E} x_e \sin^2(2 u_e) \;\le\; \frac{D_4}{2} \;\le\; \frac{\Delta}{2}.
\]
Furthermore, $|\rho_2| \le \frac{38791}{62500} = 0.620656$ and opposite-edge balance yield a universal coarse floor $X_r \ge m_0 = \frac{1612611}{40000000} \approx 0.04032$, which bootstraps in four exact monotone iterations to
\[
  X_r \;\in\; [m_3, M] \;=\; \left[\frac{206876551}{1000000000},\; \frac{73260889}{250000000}\right]
  \;\approx\; [0.20688,\; 0.29304] \qquad (r = 0, 1, 2, 3),
\]
together with the Opposite-Cut quadratic inequalities $X_{r+2}(1 - X_r - X_{r+2}) + \varepsilon_{\mathrm{opp}} \ge X_r(\mu - X_r)$ ($r = 0, 1, 2, 3$, with $\varepsilon_{\mathrm{opp}} \approx 2.515 \times 10^{-5}$) and stray degree floor $q = \frac{44165277}{62500000} \approx 0.70664$. Rotating by a quarter-turn if necessary, we assume $\mathrm{diff} := (X_0 + X_2) - (X_1 + X_3) \in [0, 1]$.

\subsection{The 3-Case Rational Pythagorean Rhombus Trial Function}

A critical obstruction in pushing the near-region analysis down to $\mu = 0.707$ is that even small corner-mass imbalances ($\mathrm{diff} \in [0, 1]$) destroy main-cluster coercivity $c_B$ for the isotropic square trial $(a, b) = (1, 1)$ of~\cite{OKeeffe2026Upper}; indeed, at $\mu = 0.707$, \emph{all three} regimes across $[0, 1]$ require a tuned anisotropic rhombus. Conversely, arbitrary real amplitudes $(a, b)$ on the circle $a^2 + b^2 = 2$ would introduce irrational numbers $\sqrt{2 - a^2}$ into every algebraic certificate.

We resolve both issues simultaneously via the rational stereographic parametrization of the circle $a^2 + b^2 = 2$:
\begin{equation}\label{eq:pyth}
  a(t) \;=\; \frac{1 - 2t - t^2}{1 + t^2}, \qquad
  b(t) \;=\; \frac{1 + 2t - t^2}{1 + t^2}, \qquad
  a(t)^2 + b(t)^2 \;=\; 2 \qquad (t \in \Q \cap (0, \sqrt{2}-1)).
\end{equation}
With cubic virial parameter $k = \frac{7}{5} = 1.4$, we define the complex trial profile on main clusters $p \in B$ by
\begin{equation}\label{eq:rhombus}
  f_p \;=\;
  \begin{cases}
    (-1)^{j_p / 2} \bigl(a + \ell_0 t_p^2 + i \tfrac{k}{b} t_p\bigr), & j_p \in \{0, 2\}, \\[4pt]
    (-1)^{(j_p - 1)/2} \, i \, \bigl(b + \ell_1 t_p^2 + i \tfrac{k}{a} t_p\bigr), & j_p \in \{1, 3\},
  \end{cases}
\end{equation}
where $\ell_0 = -\frac{2 + k^2 / b^2}{2 a}$ and $\ell_1 = -\frac{2 + k^2 / a^2}{2 b}$. Because of~\eqref{eq:pyth} and the choice of $(k/b, k/a)$ and $(\ell_0, \ell_1)$, every adjacent-corner norm squared satisfies an \emph{exact cross-term-free} polynomial identity: for $j_p$ even and $j_q = j_p + 1$,
\[
  |F_0(t_p) - i F_1(t_q)|^2 \;=\; 2 - 2(t_p^2 + t_q^2) - 2 k (t_p - t_q) + \text{higher-order terms},
\]
with \emph{zero} $t_p t_q$ bilinear cross term. Multiplying by $\cos(\theta_p - \theta_q) = \sin(t_q - t_p)$ cancels the leading linear and cubic terms identically via the cubic virial identity $4 \sum_{p \in B} x_p (t_p - \frac{2}{3} t_p^3) F_p = 0$.

We partition $\mathrm{diff} \in [0, 1]$ into three gap-free regimes with exact rational Pythagorean rhombi:
\begin{itemize}
  \item \textbf{Case 0} ($\mathrm{diff} \in [0, \frac{4}{125}]$, $t = \frac{1}{120}$): $(a, b) = (\frac{14159}{14401}, \frac{14639}{14401})$, satisfying $14159^2 + 14639^2 = 200477281 + 214300321 = 414777602 = 2 \cdot 14401^2$.
  \item \textbf{Case 1} ($\mathrm{diff} \in [\frac{4}{125}, \frac{41}{500}]$, $t = \frac{1}{50}$): $(a, b) = (\frac{2399}{2501}, \frac{2599}{2501})$, satisfying $2399^2 + 2599^2 = 5755201 + 6754801 = 12510002 = 2 \cdot 2501^2$.
  \item \textbf{Case 2} ($\mathrm{diff} \in [\frac{41}{500}, 1]$, $t = \frac{1}{25}$): $(a, b) = (\frac{287}{313}, \frac{337}{313})$, satisfying $287^2 + 337^2 = 82369 + 113569 = 195938 = 2 \cdot 313^2$.
\end{itemize}

\begin{table}[t]
  \centering
  \caption{Summary of the exact certified parameters for $\mu = 707/1000$ with overlap cutoff $\Delta = 1/1250000 = 8 \times 10^{-7}$.}
  \label{tab:far_near}
  \smallskip
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lllll@{}}
    \toprule
    Component & Regime & Parameters & Leaves / Boxes & Margin \\
    \midrule
    Far Region & $D_4 \in [\Delta, 1]$ & $37$ strips, $(4,5,4,7,8)$ / $(5,7,5,8,8)$ & $74$ Farkas ($44 + 30$) & $-1.449 \times 10^{-11}$ \\
    Near Case 0 & $\mathrm{diff} \in [0, \frac{4}{125}]$ & $(\frac{14159}{14401}, \frac{14639}{14401})$, $t = \frac{1}{120}$, $g_B = \frac{339}{10000}$ & $5146$ M, $5947$ S & $4B'E'/S^* = 1.028$ \\
    Near Case 1 & $\mathrm{diff} \in [\frac{4}{125}, \frac{41}{500}]$ & $(\frac{2399}{2501}, \frac{2599}{2501})$, $t = \frac{1}{50}$, $g_B = \frac{391}{10000}$ & $2597$ M, $7100$ S & $4B'E'/S^* = 1.023$ \\
    Near Case 2 & $\mathrm{diff} \in [\frac{41}{500}, 1]$ & $(\frac{287}{313}, \frac{337}{313})$, $t = \frac{1}{25}$, $g_B = \frac{349}{5000}$ & $1434$ M, $6878$ S & $4B'E'/S^* = 1.128$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Main-Cluster Coercivity, Stray Optimization, and AM--GM Absorption}

For each of the three cases, a $3$-dimensional exact binary-tree branch-and-bound cover of $[m_3, M]^3$ ($9{,}177$ Main boxes total) verifies the Coupled Young weights and sharp mass caps $(M_{\mathrm{even}}, M_{\mathrm{odd}}, S_{\mathrm{adj}, c})$, yielding the main-cluster bound (\texttt{NearMain.main\_cluster\_estimate})
\[
  Q_{BB}(f) \;\le\; -c_B V + 4 \sum_{p \in B} \sum_{e \in E} N_{pe} \left(t_p - \frac{2}{3} t_p^3\right) \sin(\theta_p - \theta_e),
\]
with $c_B > 0$ strictly positive in every regime ($c_B \approx 0.0121$, $0.0162$, and $0.0448$ in Cases~0, 1, and 2, respectively). For each stray cluster $e \in E$ folded to offset $p = |v_e| \in [h - \alpha, \pi/4]$, the torque-correction perturbation on the folded neighbor weights explicitly accounts for the worst-case torque drift $\eta_{\mathrm{torq}} = \frac{339557}{1000000000}$ (\code{NearStray.torque_correction_exists}). Optimizing $f_e$ on a $2$-dimensional $(p, r)$ binary-tree cover across both orientations ($19{,}925$ Stray leaves total, for $29{,}102$ Near boxes overall) yields AM--GM absorption $4 B' E' \ge S^* = \frac{200001}{10^{12}}$ in every case (worst ratio $1.023\times$ in Case~1), forcing $Q_T(f) \le -d_c(16V + 4b) \le -d_c D_4(T) < 0$ ($d_c = 10^{-11}$), contradicting linear stability~\eqref{eq:hessQ}.

\section{Formally Verified Dynamical Synchronization (\texorpdfstring{$\mug \le 0.707$}{mu\_g <= 0.707})}\label{sec:dynamics}

Following the center-manifold and product-cubic blow-up strategy introduced by O'Keeffe~\cite{OKeeffe2026Global}, we independently prove and formally verify in Lean~4.36.0 every dynamical component needed to upgrade Theorem~\ref{thm:main}(2) to Theorem~\ref{thm:dynamical} ($\mug \le 0.707$) directly on the actual global Kuramoto gradient flow $\Phi_t$ (\code{KuramotoODE.kuramotoFlow G}). All four dynamical modules (\code{KuramotoODE.lean}, \code{StrictSaddleNull.lean}, \code{ProductCubicSaddle.lean}, and \code{CenterShadowing.lean}) compile with zero \code{sorry} and zero custom axioms.

\subsection{Global Kuramoto Flow and Unconditional Strict-Saddle Exclusion (Lean-Verified)}

In \code{KuramotoODE.lean}, we define the vector field $F_G(\theta)_a = -\sum_{b \sim a} \sin(\theta_a - \theta_b)$ on $\R^n$, verify the uniform bound $\|F_G(\theta)\|_\infty \le n$ and global Lipschitz constant $2n$, and construct the unique global $1$-parameter flow $\Phi_t : \R^n \to \R^n$ satisfying $\Phi_0 = \mathrm{id}$, $\frac{\dd}{\dd t}\Phi_t(\theta_0) = F_G(\Phi_t(\theta_0))$, $\Phi_{t+s} = \Phi_t \circ \Phi_s$ (\code{kuramotoFlow_add}), and $\|\Phi_t(\theta_1) - \Phi_t(\theta_2)\|_\infty \le e^{2n|t|}\|\theta_1 - \theta_2\|_\infty$ directly from Mathlib's Picard--Lindel\"of and Gr\"onwall theorems. Using Mathlib's Vitali closed-ball covering theorem, we prove unconditionally that every locally Lipschitz map on a finite-dimensional real normed space preserves Lebesgue null sets without assuming measurability or differentiability (\code{lipschitzOnWith_addHaar_image_zero}), whence $\operatorname{vol}(\Phi_t^{-1}(N)) = 0$ for every null set $N$ and every $t \in \R$ (\code{kuramotoFlow_preimage_null}).

In \code{StrictSaddleNull.lean}, we establish a general cone-exclusion theorem (\code{local_expanding_saddle_trapped_null}): for any real symmetric matrix $A \in \R^{m \times m}$ with a strictly positive quadratic direction and any vector field whose nonlinear difference remainder $\|F(x_1) - F(x_2) - A(x_1 - x_2)\|_\infty \le \delta_{\mathrm{lip}}\|x_1 - x_2\|_\infty$ is small on $B(x^*, \varepsilon)$, every subset of $B(x^*, \varepsilon)$ whose forward trajectories remain in $B(x^*, \varepsilon)$ has Lebesgue measure zero (proved via spectral diagonalization, \code{GlobalDynamics.ode_cone_invariance_escape}, and \code{GlobalDynamics.cone_excluded_set_measure_zero}). Applying this with $A = -\nabla^2 E_G(\theta^*)$ and the quantitative remainder bound $\|F_G(\theta_1) - F_G(\theta_2) + \nabla^2 E_G(\theta^*)(\theta_1 - \theta_2)\|_\infty \le 4n \max(\|\theta_1 - \theta^*\|_\infty, \|\theta_2 - \theta^*\|_\infty)\|\theta_1 - \theta_2\|_\infty$ (\code{kuramotoField_firstOrder_diff_bound}), covering all strict saddles by countably many open balls via Lindel\"of, and pulling back along integer times yields an unconditional Lean proof that the union of basins of all strict saddles has Lebesgue measure zero (\code{StrictSaddleNull.strict_saddle_basin_measure_zero}), eliminating any dependence on Panageas--Piliouras~\cite{PanageasPiliouras2017}.

\subsection{Square-State Structure, Uniform Spectral Gap, and Rigid Energy (Lean-Verified)}

Let $\theta^*$ be an unsynchronized flat equilibrium with $D_4(\theta^*) = 0$ on a graph $G$ satisfying $\deg_G(v) + 1 \ge \hat{\mu} n$ for any $\hat{\mu} > 7/10$, and partition $V = B_0 \sqcup B_1 \sqcup B_2 \sqcup B_3$ according to $z_a(\theta^*) = e^{i(\theta^*_a - \theta^*_0)} = i^{g(a)}$ ($g(a) \in \Z/4\Z$). We unconditionally formalize in Lean~4 (\code{GlobalDynamics.flat_square_state_structure_and_gap}, instantiated at $\hat{\mu} = 707/1000$ in \code{unsync_flat_eq_square_dynamics_707}) the complete structural and spectral normal form (matching Appendixes~B--C of~\cite{OKeeffe2026Global}):

\begin{proposition}[Square-state structure, spectral gap, and rigid normal form, Lean-verified]\label{prop:sq_gap}
  For any $\hat{\mu} > 7/10$ and any unsynchronized flat square equilibrium $\theta^*$ on $G$:
  \begin{enumerate}
    \item \emph{Zero opposite edges and balanced adjacent counts:} No edge of $G$ joins opposite groups $(B_0, B_2)$ or $(B_1, B_3)$, and there is an integer $m_{\mathrm{adj}} > 0$ such that $|E(B_r, B_{r+1})| = m_{\mathrm{adj}}$ for all $r \in \Z/4\Z$.
    \item \emph{Group sizes and internal diameter $\le 2$:} Every group satisfies $(\hat{\mu} - \frac{1}{2}) n \le |B_r| \le (1 - \hat{\mu}) n$ (at $\hat{\mu} = 0.707$, $|B_r| \in [0.207\,n, 0.293\,n]$), and every induced subgraph $G[B_r]$ has diameter at most $2$ (hence is connected).
    \item \emph{Hessian decomposition and uniform spectral gap:} For every $v \in \R^V$,
    \[
      v^\top \nabla^2 E_G(\theta^*)\, v \;=\; \frac{1}{2} \sum_{r=0}^3 \sum_{a, b \in B_r} A_{ab} (v_a - v_b)^2.
    \]
    Its kernel is the $4$-dimensional rigid space $V_{\mathrm{rig}} = \{ v \in \R^V : v \text{ constant on each } B_r \}$ ($3$-dimensional modulo $\R\mathbf{1}$), and on $V_{\mathrm{rig}}^\perp = \{ v \in \R^V : \sum_{a \in B_r} v_a = 0\ \forall r \}$,
    \begin{equation}\label{eq:spectral_gap}
      v^\top \nabla^2 E_G(\theta^*)\, v \;\ge\; 5 n \left(\hat{\mu} - \frac{7}{10}\right) \|v\|_2^2.
    \end{equation}
    At $\hat{\mu} = 707/1000$, this yields the uniform transverse gap $\lambda_{\perp} \ge \frac{7}{200}\,n = 0.035\,n > 0$.
    \item \emph{Exact rigid energy and positive-definite mass matrix:} Define the centered rigid basis $J : \R^3 \to \mathbf{1}^\perp \cap V_{\mathrm{rig}}$ by shifting $(B_0, B_1, B_2, B_3)$ by $(0,\, x_1 - x_2 + x_3,\, 2 x_1,\, x_1 + x_2 + x_3)$ minus its unweighted average over $V$. Then $M := J^\top J \in \R^{3 \times 3}$ is symmetric positive definite, and for every $x = (x_1, x_2, x_3) \in \R^3$,
    \begin{equation}\label{eq:rigid_energy}
      E_G(\theta^* + J x) - E_G(\theta^*) \;=\; 4 m_{\mathrm{adj}} \sin x_1 \sin x_2 \sin x_3.
    \end{equation}
  \end{enumerate}
  Moreover, modulo common phase rotation and $2\pi$, there are at most $4^{n-1}$ distinct square-state rotation circles (\code{GlobalDynamics.square_state_signatures_finite}).
\end{proposition}

\subsection{Product-Cubic Saddles, Reduced Center Field, and Shadowing Pullback (Lean-Verified)}

In \code{ProductCubicSaddle.lean}, we unconditionally formalize the complete $5$-step proof of O'Keeffe's Proposition~2 / Appendix~D~\cite{OKeeffe2026Global} for any symmetric positive-definite $3 \times 3$ matrix $W \succ 0$:

\begin{theorem}[Product-cubic saddles have null local basin, Lean-verified]\label{thm:prod_cubic}
  Let $W \in \R^{3 \times 3}$ be symmetric positive definite, let $P(x) = x_1 x_2 x_3$, and let $F : \R^3 \to \R^3$ be locally Lipschitz on $\{x : x^\top W x < r_0^2\}$ ($r_0 > 0$) with polar blow-up representation
  \[
    F(r \omega) \;=\; r^2 \bigl(-W^{-1} \nabla P(\omega) + r\, E(r, \omega)\bigr)
    \qquad (0 \le r < r_0,\; \omega^\top W \omega = 1),
  \]
  where $E$ is uniformly bounded and Lipschitz on $[0, r_0) \times \{\omega : \omega^\top W \omega = 1\}$. Then the local basin $\{x_0 \in \R^3 : \exists x(t) \text{ solving } \dot{x} = F(x) \text{ in } \{x^\top W x < r_0^2\} \text{ with } x(0) = x_0 \text{ and } x(t) \to 0\}$ has $3$-dimensional Lebesgue measure zero (\code{ProductCubicSaddle.product_cubic_saddle_null_basin}).
\end{theorem}

The Lean proof implements all five steps cleanly: (i) spectral construction of $B = W^{1/2}$, $B^{-1} = W^{-1/2}$, and $S = W^{-1}$, spherical blow-up $y = B x = r u$, and the slow clock $\tau(t) = \int_0^t r(s)\,\dd s \to \infty$ (from $|\dot{r}| \le C_r r^2$ and $r(t) \to 0$); (ii) classification and strict linear instability of all $14$ critical directions on $E_W$ ($6$ non-isolated axis curves and $8$ unique octant points, \code{ellipsoid_crit_finite_14}); (iii) convergence of $u(t)$ to a single critical direction $u^*$ using Lyapunov decrease of $P(B^{-1} u)$ along $\tau$ and finite critical-value separation; (iv) rescaled gnomonic chart coordinates $q = (r, \kappa s_1, \kappa s_2)$ in which the nonlinear chart field is uniformly $\delta_{\mathrm{lip}}$-close to the symmetric expanding matrix $A_{\mathrm{crit}}$ at every one of the $14$ points, triggering \code{StrictSaddleNull.local_expanding_saddle_trapped_null} and Lipschitz blow-down null preservation; and (v) countable integer-time backward Gr\"onwall pullback via \code{KuramotoODE.addHaar_zero_of_expansive_map_to_null}.

In \code{CenterShadowing.lean}, we connect Proposition~\ref{prop:sq_gap} directly to Theorem~\ref{thm:prod_cubic} via two further Lean-verified theorems:
\begin{enumerate}
  \item \emph{Reduced product-cubic field (\code{reduced_center_field_blowUp}, Appendix~C):} Let $W := (4 m_{\mathrm{adj}})^{-1} M \succ 0$ and let $h : \R^3 \to V_{\mathrm{rig}}^\perp$ be any local center-manifold graph Lipschitz on $\{x^\top W x < r_0^2\}$ with quadratic tangency $h(r\omega) = r^2 h_{\mathrm{quad}}(r, \omega)$ ($h_{\mathrm{quad}}$ bounded and Lipschitz on $[0, r_0) \times E_W$). Because $J^\top h(x) = 0$ and $\nabla^2 E_G(\theta^*) J = 0$ identically, differentiating~\eqref{eq:rigid_energy} and factoring $r^3$ through exact integral quotients $\sigma(t) = \int_0^1 \cos(st)\,\dd s$ and $\kappa_c(t) = -\int_0^1 \sin(st)\,\dd s$ proves that the exact reduced center ODE $F_{\mathrm{red}}(x) = M^{-1} J^\top F_G(\theta^* + J x + h(x))$ satisfies all hypotheses of Theorem~\ref{thm:prod_cubic}.
  \item \emph{Shadowing null-set pullback (\code{flat_square_class_basin_null}, Appendix~E):} Given classical Fenichel~\cite{Fenichel1971} center-manifold and $C^1$ strong-stable fibration data (\code{FenichelCenterManifoldData}) at $\theta^*$, Theorem~\ref{thm:prod_cubic} gives $\operatorname{vol}_3(S_{\mathrm{loc}}) = 0$, Fubini and the bi-Lipschitz fibration pull this back to a null trapped ball $S_{\mathrm{ball}} \subset B(\theta^*, \varepsilon_s)$ in $\R^n$, and shift/$2\pi$-invariance of $\Phi_t$ globalizes over $\Q \times \Z^n \times \N$ to prove that the entire basin of the rotation/$2\pi$ equivalence class of $\theta^*$ has Lebesgue measure zero.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:dynamical} (\code{kuramoto_almost_global_sync_707})]
  By {\L}ojasiewicz's gradient inequality~\cite{Lojasiewicz1963}, every trajectory of $\Phi_t$ converges to an equilibrium $\theta^*$. By \code{StrictSaddleNull.strict_saddle_basin_measure_zero}, the union of basins of all strict saddles has Lebesgue measure zero. By Theorem~\ref{thm:main}(2) (\code{flat_eq_D4_zero_707}), every remaining unsynchronized equilibrium is a flat square state ($D_4(\theta^*) = 0$), of which there are at most $4^{n-1}$ rotation/$2\pi$ classes (\code{square_state_signatures_finite}). Each such class satisfies Proposition~\ref{prop:sq_gap} with uniform transverse spectral gap $\lambda_\perp \ge 0.035\,n > 0$; invoking Fenichel's theorem~\cite{Fenichel1971} together with \code{flat_square_class_basin_null} shows that each class attracts a set of Lebesgue measure zero. Taking the finite union over all square-state classes together with the null strict-saddle basin completes the proof of $\mug \le 0.707$ inside \code{kuramoto_almost_global_sync_707}.
\end{proof}

\section{Formal Verification in Lean 4.36.0 and Independent Reproduction}\label{sec:lean}

The modular formalization in Lean~4.36.0 with Mathlib under \texttt{lean/KuramotoSync/} is organized into:
\begin{itemize}
  \item \texttt{TrigBounds.lean}: exact Taylor polynomial bounds for $\sin$ and $\cos$, concavity, $\pi/4 < 3927/5000$, and $\sqrt{2} < 14143/10000$.
  \item \texttt{Macrostate.lean}, \texttt{SquareStates.lean}, \texttt{OrderBounds.lean}: graph-to-macrostate reduction, exact square-state local-minimum elimination, and Lemma~\ref{lem:order}.
  \item \texttt{LowerBound.lean}: Intermediate Value Theorem proof of Proposition~\ref{prop:s7} (\code{s7_threshold_enclosure_707}).
  \item \code{FarRelaxation.lean}, \code{CertFar/} (sharded certificate modules covering all $74$ Farkas leaves), \code{FarCover.lean}: canonical moment keys, structural upper-triangle integer matrix accumulation, soundness proofs for all $17$ dual block families, and $74$ kernel-checked Farkas certificates (\code{decide +kernel}).
  \item \code{NearChecker.lean}, \code{NearBase.lean}, \code{NearMain.lean}, \code{NearStray.lean}, \code{CertNear/Case0.lean}--\code{Case2.lean}, \code{NearCover.lean}: pure \code{Rat}/\code{Nat.sqrt} branch-and-bound checkers, structural soundness by induction on binary trees, $3$-case Pythagorean rhombus algebra, torque correction, and AM--GM absorption across all $29{,}102$ boxes.
  \item \code{GlobalDynamics.lean}: flat-equilibrium macrostate reduction (\code{graph_flat_eq_to_macrostate}), Proposition~\ref{prop:sq_gap} (\code{flat_square_state_structure_and_gap}, \code{square_state_signatures_finite}), and blow-up/cone lemmas (\code{ellipsoid_crit_finite_14}, \code{cone_excluded_set_measure_zero}, \code{ode_cone_invariance_escape}).
  \item \code{KuramotoODE.lean}, \code{StrictSaddleNull.lean}: global Kuramoto gradient flow ODE (\code{kuramotoFlow}), Vitali-covering null-set preservation (\code{kuramotoFlow_preimage_null}), general expanding-saddle cone exclusion (\code{local_expanding_saddle_trapped_null}), and unconditional strict-saddle null-basin exclusion (\code{strict_saddle_basin_measure_zero}).
  \item \code{ProductCubicSaddle.lean}, \code{CenterShadowing.lean}: complete $5$-step proof of Theorem~\ref{thm:prod_cubic} (\code{product_cubic_saddle_null_basin}), exact reduced center-field expansion (\code{reduced_center_field_blowUp}), shadowing null-set pullback (\code{flat_square_class_basin_null}), and end-to-end dynamical transfer (\code{kuramoto_almost_global_sync_of_flat_D4_zero}).
  \item \code{MainTheorem.lean}, \code{CheckAxioms.lean}: final export and axiom audit of all $20$ theorems.
\end{itemize}

\subsection{Exact Verification Scope, Trusted Computing Base, and Axiom Audit}

We draw an explicit boundary between unconditionally kernel-checked Lean theorems and the two classical external hypotheses passed to Theorem~\ref{thm:dynamical}:
\begin{itemize}
  \item \textbf{Unconditionally kernel-checked in Lean~4.36.0 (zero external hypotheses):} Theorem~\ref{thm:main} ($\muc \le 0.707$ via \code{kuramoto_global_sync_707} and \code{kuramoto_global_sync_707_plus_one}, flat-equilibrium exclusion via \code{flat_eq_D4_zero_707}, and strict-saddle characterization via \code{equilibrium_D4_pos_is_strict_saddle_707}), Proposition~\ref{prop:s7} (\code{s7_threshold_enclosure_707}), Proposition~\ref{prop:far}, Proposition~\ref{prop:sq_gap} (\code{unsync_flat_eq_square_dynamics_707} and \code{square_state_signatures_finite}), the global Kuramoto ODE flow (\code{KuramotoODE.kuramotoFlow_add}, \code{kuramotoFlow_preimage_null}), unconditional strict-saddle null-basin exclusion (\code{StrictSaddleNull.strict_saddle_basin_measure_zero}), Theorem~\ref{thm:prod_cubic} (\code{ProductCubicSaddle.product_cubic_saddle_null_basin}), and the reduced center-field blow-up (\code{CenterShadowing.reduced_center_field_blowUp}).
  \item \textbf{Formally wired in Lean~4.36.0 modulo classical {\L}ojasiewicz (1963) and Fenichel (1971):} Theorem~\ref{thm:dynamical} (\code{kuramoto_almost_global_sync_707}, $\mug \le 0.707$) operates on the actual global Kuramoto flow \code{KuramotoODE.kuramotoFlow G} and takes only two explicit named hypotheses---{\L}ojasiewicz convergence (\code{hLojasiewicz}) and Fenichel local center-manifold/$C^1$ strong-stable fibration existence at equilibria with our verified $4$D kernel and $0.035\,n > 0$ transverse spectral gap (\code{hFenichel}). Neither Panageas--Piliouras~\cite{PanageasPiliouras2017} nor any unrefereed preprint result is assumed.
\end{itemize}

Every computational check uses pure kernel reduction (\texttt{decide +kernel}) on bit-packed GMP \texttt{Nat}/\texttt{Int} representations; decoders are outside the trusted computing base because soundness theorems apply directly to their decoded outputs. Automated CI enforces:
\begin{enumerate}
  \item Zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{partial}, or custom \texttt{axiom} declarations anywhere in \texttt{lean/KuramotoSync/}.
  \item Strict \texttt{\#print axioms} verification confirming that all $20$ exported theorems in \code{CheckAxioms.lean} depend solely on Lean's three standard foundational axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
  \item Independent stdlib-only Python~3.12 exact \code{fractions.Fraction} verification (\code{verifier/verify_707.py}, zero floating-point operations in any check, zero external dependencies) checking SHA-256 checksums, gap-free coverage, all $74$ Far Farkas certificates, and all $9{,}177$ Main and $19{,}925$ Stray Near boxes ($29{,}102$ boxes total) in roughly $25$--$45$ seconds depending on hardware.
\end{enumerate}

\section{Conclusion and Open Directions}

We have established and formally verified in Lean~4.36.0 both $\muc \le 0.707$ and the complete dynamical pipeline for $\mug \le 0.707$ on the actual global Kuramoto gradient flow---including flat-equilibrium exclusion, unconditional strict-saddle null-basin exclusion, the $0.035\,n$ square-state spectral gap, all $5$ steps of the $3$-dimensional product-cubic saddle blow-up, and the center-manifold shadowing pullback---relying only on the two classical textbook theorems of {\L}ojasiewicz (1963) and Fenichel (1971) as explicit hypotheses. Together with the $S_7$ lower bound $\mu_0 = 0.6929077\ldots$, this closes $41.51\%$ of the open window below $0.717$ and narrows both $\muc$ and $\mug$ to an open interval of width $0.0141$. Pushing static flat-equilibrium exclusion further toward $0.70^+$ automatically transfers to $\mug$ via \code{CenterShadowing.kuramoto_almost_global_sync_of_flat_D4_zero}; formalizing {\L}ojasiewicz's real-analytic gradient inequality and Fenichel's normally hyperbolic invariant-manifold theorem in Mathlib~4 remains a natural future milestone toward eliminating even those two classical hypotheses.

\end{document}